\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,hyperref}

\title{Eight Rational Points on a Genus-Three Octic by Gaussian Descent}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
We determine the rational points of a genus-three curve whose defining octic splits into conjugate Gaussian quartics. Four squareclasses reduce to a single elliptic curve over $\mathbb Q(i)$. An explicit isogeny descent bounds its rank, and the leading residue of a formal parameter at 7 excludes all unwanted rational inputs. The curve has six affine rational points and two rational points at infinity.
\end{abstract}
We apply the covering and elliptic Chabauty strategy of \cite{bf,bruin}. The useful feature here is that once the descent has restricted the residue disks, only one leading digit of one multiple is needed. The finite computations are specified below and supplied with an exact replay.

\section{The curve and the result}
Write
\[
 P(v)=5v^8-16v^7-28v^6+112v^5+126v^4-112v^3-28v^2+16v+5 .
\]
\textbf{Theorem.} The smooth projective model of $y^2=5P(v)$ has exactly
\[
 (0,\pm5),\quad (1,\pm20),\quad(-1,\pm20),\quad
 (1/v,y/v^4)=(0,\pm5)
\]
as rational points, the last pair written in the infinity chart.

The discriminant of $P$ is $2^{64}3^45^6$ by the resultant with its derivative, so the double cover has eight simple branch points and genus three. The displayed points follow by substitution. We prove completeness.

\section{Gaussian squareclasses}
Set $K=\mathbb Q(i)$ and write the input as a primitive pair $(m:n)$, allowing $n=0$. Define
\[
 N=m^2+n^2,\quad L=N^2-8m^2n^2-2mn(m^2-n^2),\quad F=2L+iN^2 .
\]
Expansion gives $F\overline F=P_h(m,n)$, the homogenization of $P$. Thus $5F\overline F$ is an integer square and $F\overline F$ is five times a square. A Gaussian prime away from 2 and 5 dividing both conjugates would divide $N,L$. Then $n$ is a unit locally and $m^2=-n^2$ in the residue field, so $0=L=4n^3(2n+m)$ there, forcing $5n^2=0$. This excludes inert factors outside the stated support and forces even valuations at the split primes there.

For opposite parity the valuation at $1+i$ is zero. When both entries are odd, $N$ has 2-adic valuation one and $L\equiv4\bmod8$. The two terms in $F$ have Gaussian valuations six and four, hence their sum has valuation four. The valuations at $2+i$ and $2-i$ sum to an odd number. Unique factorization now gives
\[
 F=\delta W^2,\qquad \delta\in\{2+i,i(2+i),2-i,i(2-i)\},\quad W\in\mathbb Z[i].
\]
Conversely each representation gives the two signs of $5W\bar W$ in homogeneous coordinates. For the four choices in order, the numbers of pairs modulo eight with at least one odd coordinate and some solution $W$ are $48,0,16,0$. To reproduce this exclusion form the set of $\delta(a+bi)^2$ for $0\le a,b<8$, reduce both coordinates and test membership for each primitive pair. This removes both unit twists.

Write $f(v)=F(v,1)$ and $\sigma(v)=(v-1)/(v+1)$. The identity
\[
 (v+1)^4 f(\sigma(v))=-4\overline{f(v)}
\]
for rational $v$ takes the $2-i$ cover to the $2+i$ cover, since $-4=(2i)^2$. Homogenizing includes the pole and infinity. We will prove that the latter cover has only $0,\infty$ as rational inputs. The former then contributes only $1,-1$.

\section{An elliptic curve and a rank bound}
Put $\delta=2+i$, $c=(8-4i)/5$, $d=(-22+16i)/5$, $u=(3+i)/5$. On this cover
\[
 w^2=f(v)/\delta=v^4-cv^3+dv^2+cv+1 .
\]
For $v\ne0$ finite set
\[
 x=\frac{2(w+1)+cv}{v^2},\qquad q=\frac{(x^2-4)v-cx+2c}{2}.
\]
Substitution yields $q^2=(x-2)(x^2+(d+2)x+2d-c^2)$. With $X=(x-2)/u^2$, $Y=q/u^3$ this gives
\[
 E:\quad Y^2=X^3+aX^2+bX,\qquad a=4\delta,\quad b=24\delta^2.
\]
Only the forward map at finite nonzero inputs is required.

For the usual 2-isogeny the other model has $a'=-2a,b'=a^2-4b=-80\delta^2$. The two descent images in $K^\times/K^{\times2}$ have product of sizes $2^{r+2}$, where $r$ is the rank over $K$ \cite[Section X.4]{silverman}, \cite[Eq.~(2.2)]{zywina}. The map sends the origin to 1, $(0,0)$ to the class of $b$, and other points to the class of $X$, using the corresponding coefficient on each model. Away from the primes of $b$, a positive valuation of $X$ forces $2v(Y)=v(X)$ and a negative one forces $2v(Y)=3v(X)$. Thus it suffices to test the sixteen subset products in each row below. The right column records the survivors of necessary tests.
\[
\begin{array}{c|c|c}
 &\text{generators}&\text{survivors}\\ \hline
 E&i,1+i,3,2+i&1,3i\\
 E'&i,1+i,2+i,2-i&1,5,i,5i
\end{array}
\]
Indeed for each product $e$, writing $X=e(U/V)^2$ requires
\[
 R^2=eU^4+aU^2V^2+(b/e)V^4
\]
with the primed coefficients on the other model. The special classes are included by allowing zero coordinates. Over each local ring normalize one coordinate to a unit. The right side is integral and so is $R$. For reproducibility the entire finite test is as follows.
\begin{enumerate}
\item Use $\mathbb Z[i]/(32)$ and $\mathbb Z[i]/(27)$ with maximal ideals generated by $1+i$ and 3 respectively. Also use $\mathbb Z/(625)$ twice, sending $i$ to $443$ and $182$ respectively and using the ideal generated by 5.
\item In each ring form the list of all squares. For each candidate evaluate the right side at all $(z,1)$ in the ring and all $(1,z)$ for $z$ in the maximal ideal. Discard the candidate if no value belongs to the square list in either chart. Intersect the survivor sets over the four tests.
\end{enumerate}
This gives $2^{r+2}\le8$. For an equality check, $G=(-12i,12+12i)$ lies on $E$. The good reductions at $(13,i-5)$ and $(17,i-4)$ have orders 18 and 22 by counting the two possible signs for every nonzero square, one point for each zero and the point at infinity. Prime-to-characteristic torsion injects under good reduction \cite[Chapter VII]{silverman}. In particular the 13- and 17-primary parts vanish by the opposite reductions, and all other torsion has order dividing two. Thus $G$ is nontorsion and $r=1$.

\section{One leading digit suffices}
Work over $\mathbb Q_7(i)$ with ring $\mathcal O=\mathbb Z_7[i]$. The model has good reduction. At any global point with $X$ a local unit its reduction must be a square, since $(3-3i)^2=3i$ in $\mathbb F_{49}$. For the seven rational input residues, test $w=a+bi$ with $0\le a,b<7$ in the normalized quartic. Only $0,1,-1$ give roots. At 1 the two $X$-values are $1+5i,3+i$ and at $-1$ they are $4+6i,6+2i$. All are nonsquares, as seen by raising to power 24. This eliminates both nonzero residues. The involution $(v,w)\mapsto(-1/v,w/v^2)$ preserves the quartic and interchanges the zero and infinity disks.

In the kernel of reduction use $T=-(X+a/3)/Y$, the standard parameter after integral translation to short form. Exact addition gives
\[
                  T([52]G)\equiv14\pmod{49}.
\]
For example double to obtain $4G,16G,32G$ and add these three points over $K$. With secant slope $\lambda$ (or $(3X^2+2aX+b)/(2Y)$ for doubling), use $X_3=\lambda^2-a-X_1-X_2$ and $Y_3=\lambda(X_1-X_3)-Y_1$. The multiplier 52 is the order of the reduction over $\mathbb F_{49}$ by the same count as above.

For $T\ne0$ in $7\mathcal O$ consider its first nonzero digit $7^{-\operatorname{ord}_7 T}T\bmod7$ up to multiplication by $\mathbb F_7^\times$. Multiplication by a nonzero integer preserves this class. For an integer prime to seven this follows from the linear term in the integral formal group. For multiplication by seven the series is $7T+O(T^3)$ since inversion acts by negation and the series is odd \cite[Chapter IV]{silverman}. Thus the valuation rises by exactly one and the digit persists. Every nonzero global point in the kernel consequently has digit in $\mathbb F_7^\times$: rank one gives equal nonzero integer multiples of it and $[52]G$ after killing torsion, and the kernel has no torsion by the same valuation argument.

Now suppose $0\ne v\in7\mathbb Z_7$ is rational and choose the sign with $w\equiv1\bmod7$. Then $v^2 x\equiv4$ and $v^3q\equiv8\bmod7$. The image is a finite point in the kernel, since $X$ has negative valuation, and
\[
                T/v\equiv-u/2\pmod7 .
\]
The right side is outside $\mathbb F_7$. Since $v$ is rational this contradicts the digit condition, finishing the proof.

\paragraph{Verification files.}
The \href{https://github.com/Aky-lab/gaussian-octic-rational-points/tree/v1.0}{versioned repository} includes the source and replay instructions. Python recomputes the descent and residue tables and the exact multiple. Lean checks the norm expansion and the quartic change of variables after clearing denominators. The Lean checks cover individual steps only.
\section*{Research support}
I welcome support from AI research laboratories, particularly access to advanced models and computing time to extend this work and its formal verification.

\end{document}